\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Prescribed Split Quotients}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Intrinsic Realization of Prescribed Split Quotients and Obstruction Filtrations},
  pdfkeywords={Subdirect products, group equations, nilpotent groups, projection closures, commutator pairings}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newcommand{\F}{\mathbb F}

\newcommand{\JJ}{\mathcal J}

\newcommand{\Cls}{\operatorname{class}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Intrinsic Realization of Prescribed Split Quotients\\and Obstruction Filtrations}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Partition the coordinates of a subgroup of a finite direct product
into two blocks. Two block values, each attained separately, can be
joined precisely when they agree in a common quotient. We give a finite criterion
for a prescribed chain of normal subgroups of this quotient to record,
at every order $j$, exactly the differences missed by all tests on at
most $j$ coordinates. After factoring generators inside the quotient,
one computes the required subgroups by recursion on subsets of each block.
A split of sizes $l,r$ can hide every difference at order $k$ for
\emph{every} finite nilpotent quotient of class at most $c$ precisely
when $\lceil l/c\rceil+\lceil r/c\rceil>k$. For an individual group at
$l+r=2k$, the answer is determined by its class and commutator pairing.
In higher class we lift solutions from the associated graded Lie ring by
linear equations over finite abelian groups. For every prime $p$ and
$c\ge3$ we construct two $p$-groups of class $c$ with isomorphic graded
Lie rings and isomorphic quotients by the last lower central term.
On the minimum-length split $2+c$, only one admits full survival
at order two.
\end{abstract}


\section{What can survive every small test?}\label{sec:intro}

Suppose that one record supplies the coordinates on a set $L$, and
another supplies those on a disjoint set $R$. Each record occurs in
a given relation. We want to know whether they occur together.
One can test every selection of at most $k$ coordinates of the
combined record, allowing a different witness for each selection.
How much disagreement between the two records can these tests miss?

For a group relation the disagreement has a natural value in a
group $Q$. To see why the shapes of the blocks matter, take six
coordinates and test all triples. With three coordinates on each
side, \emph{every} finite group of nilpotency class two can occur as
$Q$ with every difference undetected. With two coordinates on the
left and four on the right, some groups of class two can occur this way
and others cannot. In fact, for every prime $p$ the two rows of the
following table exhibit the distinction. The group $E_p$ has order
$p^6$ and its commutator pairing is the exterior product on $\F_p^3$.
We construct it in Example~\ref{ex:exterior}.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Prescribed group & $3+3$ & $2+4$\\
\midrule
Upper unitriangular $3\times3$ matrices over $\F_p$ & yes & yes\\
$E_p$ & yes & no\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The inverse problem}
Let $I=L\sqcup R$ with $l=|L|\ge1$, $r=|R|\ge1$ and $n=l+r$.
All groups under consideration are finite unless stated otherwise.
For $H\le\prod_{i\in I}G_i$ write $H_S=\pi_S(H)$ and
$K_S=\ker(\pi_S|_H)$ for $S\subseteq I$. We take $G_i$ to be the
actual coordinate images. Put
\[
 H^{[j]}=\{t\in\textstyle\prod_iG_i:\pi_S(t)\in H_S
                         \text{ whenever }|S|\le j\}.
\]
The \emph{split quotient} is $Q=H/(K_LK_R)$, with quotient map $q$.
There are induced epimorphisms $f_L:H_L\to Q$ and $f_R:H_R\to Q$.
For $h\in H$ these maps satisfy $f_L(\pi_L h)=q(h)=f_R(\pi_R h)$.
Define the \emph{difference} of $(x,y)\in H_L\times H_R$ to be
$f_L(x)f_R(y)^{-1}$. The possible differences at order $j$ form the
\emph{obstruction filtration}
\begin{equation}\label{eq:defC}
 C_j=\{f_L(x)f_R(y)^{-1}:(x,y)\in (H_L\times H_R)\cap H^{[j]}\},
 \qquad Q=C_1\ge\cdots\ge C_n=1.
\end{equation}
Each $C_j$ is normal in $Q$ by Lemma~\ref{lem:point} below.
Normality requires a proof since the difference map need not be
a homomorphism. A tuple passing the $j$-tests need not supply a
genuine value on a block of size greater than $j$.

We fix the split and the group $Q$, allowing the coordinate groups
and $H$ to vary. A flag $Q=D_1\ge\cdots\ge D_n=1$ of normal subgroups
is \emph{realizable} if a single identification of the split quotient
with $Q$ takes every $C_j$ to $D_j$. We also ask when $C_k=Q$ can
hold without specifying any subsequent terms. We call this
\emph{full survival at order $k$}. Except where indicated, $2\le k<n$.

\subsection{Main results}
A mixed test is a pair of nonempty sets $U\subseteq L$,
$V\subseteq R$. Its size is $|U|+|V|$. For each mixed test of size
$j$, factor each member $g$ of a fixed generating list of $D_j$ as
$g=xy$ in $Q$. Label $x$ by $U$ on the left and $y$ by $V$ on
the right. A factor labelled by its whole block must be $1$.
On each side begin with the normal subgroups generated by letters
whose labels contain a given set, putting $Q$ at the empty set.
Take the least enlargement that is decreasing under inclusion, has
normal entries, and puts the commutator of any two entries in the
entry at the union of their labels.
Write $A_U^\circ,B_V^\circ$ for the resulting subgroups.

\begin{mainA}[The entire filtration]\label{ma}
The flag is realizable if and only if there is one choice of all
factorizations for which
\[
 D_j=\bigcap_{\substack{\varnothing\ne U\subseteq L,\ \varnothing\ne V\subseteq R\\
                         |U|+|V|=j}} A_U^\circ B_V^\circ
 \qquad(2\le j\le n).
\]
The test works for any finite generating lists. For fixed factors the
closure takes one pass through the subsets in order of increasing size.
One can realize both block images by groups determined by their
projections on at most two coordinates.
\end{mainA}

For full survival the familiar class bound is
$\Cls(Q)\le\lfloor(n-2)/(k-1)\rfloor$. It is attained for each split
\cite[Theorems~6.1 and~7.3]{Li1}. The next result exchanges the
quantifiers, asking which splits work for all groups in a given class.

\begin{mainB}[Universal splits]\label{mb}
Fix $c\ge1$. The split admits full survival at order $k$ for
\emph{every} finite nilpotent group of class at most $c$ if and only if
\begin{equation}\label{eq:ceil}
                   \ceil{l/c}+\ceil{r/c}>k.
\end{equation}
For each $c$ and each prime $p$ a single three-generator $p$-group of
class $c$ witnesses necessity for all $l,r,k$.
\end{mainB}

For $n=2k$, Theorem~\ref{th:half} decides the question for an
individual group by an idempotent and its adjoint. In higher class
we obtain a finite system of commutator equations. For a group of
class $c\ge2$ we first solve the corresponding equations in
$\gr Q=\bigoplus_{i\ge1}\gamma_i(Q)/\gamma_{i+1}(Q)$.
For each initial solution, there are then $c-2$ successive linear
lifting tests. Each test may have more than one solution.

\begin{mainC}[The last lift matters]\label{mc}
For every prime $p$ and every $c\ge3$ there are finite $p$-groups
$Q_0,Q_1$ of class $c$ with
\[
 \gr Q_0\cong\gr Q_1,\qquad
 Q_0/\gamma_c(Q_0)\cong Q_1/\gamma_c(Q_1)
\]
such that on the split $2+c$ at order two, $Q_0$ admits full
survival and $Q_1$ does not. For any fixed finite generating list of
$Q_1$, the graded test has a unique solution. It lifts through every
step before the last. Every branch reaching the last lift has an
inconsistent equation with zero linear part.
\end{mainC}

The length $c+2$ in Theorem~C is minimal for full survival of a
class-$c$ group at order two. Section~\ref{sec:rigid} gives further
necessary conditions at the minimum length for every $k$.

\subsection{Related work}
Goursat's lemma describes a subgroup of a two-factor product by
a common quotient of the two images \cite[Theorem~2.1]{BSZ}.
For subdirect products on many coordinates, nilpotency constraints
arise from kernels with trivial intersection. See Kearnes, Mayr and
Ru\v{s}kuc \cite[Theorem~2.1]{KMR} and the constructions of
Ferudun \cite{Fer}. The ordered products used to realize kernel
images are related to filtered cube groups
\cite[Lemma~6.4]{GT} and the face subgroups of \cite[\S3]{KMR}.

The precise starting points here are the split construction of
\cite[\S\S6--7]{Li1} and the one-block realization theorem of
\cite[Theorem~2.2]{Li2}. The filtration of normal quotients in
\cite[Theorem~2.3]{Li2} concerns a subgroup normal in its test
closure. In \eqref{eq:defC} the quotient is shared by two blocks,
and the diagonal in $Q\times Q$ need not be normal.
When one block is a singleton, the commutator inclusions on the flag
suffice \cite[Corollary~7.4]{Li1}. Example~\ref{ex:quaternion} shows
why these inclusions alone fail on a balanced split. Section~\ref{sec:blocks}
includes proofs of the background facts needed here.

The commutator closure on one block is an instance of filter
generation over a preordered monoid \cite[Theorem~3.3]{Filters}.
Here the operation is union and the order is inclusion.
If $S\subseteq\bigcup_i T_i$ then $S=\bigcup_i(S\cap T_i)$,
which gives the required refinement property.
Theorem~A couples two such filters by the generator factorizations
and tests their products for equality with the prescribed flag
after intersection.

Two other comparisons concern the tools used below. Wilson
\cite[Theorem~4.4]{Wilson} uses self-adjoint idempotents to describe
orthogonal decompositions of bilinear maps. Our condition is that
the difference of an idempotent and its adjoint be invertible.
Matei and Suciu \cite[Theorem~3.4]{MS} turn homomorphism lifting
through abelian extensions into equations on generators. In our
problem the length of each commutator determines the layer in which
its equation is tested. This gives one linear operator per step,
fixed by the initial graded choice, and the sharp example of Theorem~C.

Sections~\ref{sec:flag} and~\ref{sec:univ} prove Theorems~A and~B.
Section~\ref{sec:lift} develops the lifting test used to prove
Theorem~C in Section~\ref{sec:last}.

\section{Kernel images on two blocks}\label{sec:blocks}
We use $[x,y]=x^{-1}y^{-1}xy$, with longer commutators left-normed
unless parentheses specify otherwise. Put $\gamma_1(Q)=Q$ and
$\gamma_{i+1}(Q)=[\gamma_i(Q),Q]$. The trivial group has class zero.

For a nonempty finite set $M$, call a family $(D_S)_{S\subseteq M}$
of normal subgroups of $Q$ a \emph{diagram} if
\begin{equation}\label{eq:law}
 D_\varnothing=Q,\quad D_M=1,\quad
 D_T\le D_S\ (S\subseteq T),\qquad
 [D_S,D_T]\le D_{S\cup T}.
\end{equation}
The last inclusion expresses a simple fact about coordinates.
A commutator is trivial wherever either input is trivial.

\begin{lemma}[Differences at a split]\label{lem:point}
The subgroups $A_U=q(K_U)$ for $U\subseteq L$ and
$B_V=q(K_V)$ for $V\subseteq R$ are diagrams. A pair
$(x,y)\in H_L\times H_R$ passes the test on $U\cup V$
exactly when $f_L(x)f_R(y)^{-1}\in A_U B_V$.
In particular, for $2\le j\le n$,
\begin{equation}\label{eq:J}
 \JJ_j=\{(U,V):\varnothing\ne U\subseteq L,\ \varnothing\ne V\subseteq R,\
                       |U|+|V|=j\},\qquad
 C_j=\bigcap_{(U,V)\in\JJ_j}A_U B_V .
\end{equation}
\end{lemma}
\begin{proof}
The kernel inclusions give \eqref{eq:law}. Lift $x$ and $y$
separately to $a,b\in H$. The test passes if and only if
$aK_U\cap bK_V\ne\varnothing$, equivalently $ab^{-1}\in K_UK_V$
by normality. The product contains $\ker q=K_LK_R$, so this can
be checked in $Q$. In particular the full test means equality
of the images. Every value in the intersection occurs by choosing
$y=1$ and lifting the value on the left. Tests on one side impose
no restriction, and every smaller mixed test extends to one of
size $j$.
\end{proof}

\begin{proposition}[Realizing two diagrams]\label{prop:real}
Every two diagrams on $L$ and $R$ with values in $Q$ occur in
Lemma~\ref{lem:point}. One can arrange $H_L=H_L^{[2]}$ and
$H_R=H_R^{[2]}$. If $Q$ is a $p$-group, all factors can be
chosen to be $p$-groups.
\end{proposition}
\begin{proof}
We recall the construction of \cite[Proposition~7.2]{Li1},
giving the details to specify the quotient maps. For a diagram
on $M$, let $u_S(g):2^M\to Q$ equal $g$ on the supersets of $S$
and $1$ elsewhere. Form the functions
\[
              w=\prod_{S\subseteq M}u_S(g_S),\qquad g_S\in D_S,
\]
in an order extending inclusion. They form a subgroup under
pointwise multiplication. Indeed, the commutator of two factors
is $u_{S\cup T}([g_S,g_T])$. Thus each factor normalizes the
product of the later factors, starting from the last and working
backwards. From $w(T)$ one recovers $g_T$ by cancelling the known
factors indexed by proper subsets of $T$.

For coordinate $i$ take the restriction of $w$ to the subsets
avoiding $i$, and use the image of this restriction as the coordinate
group. The combined map is injective since $g_M=1$ and every
proper coefficient appears. Its image $P_M$ is pairwise determined.
In fact the coordinate records of a pairwise consistent tuple give
identical coefficients on overlaps, so one can read off a single
list of proper coefficients and set the last coefficient to $1$.
This also covers a one-element block.

Evaluation at $M$ gives an epimorphism $f_M:P_M\to Q$ by the
constant functions. If the coordinates in $S$ are trivial, then
$g_T=1$ unless $S\subseteq T$. Hence $f_M$ maps this kernel
into $D_S$, and $u_S(g)$ shows that it maps onto $D_S$.
Now take
\[
              H=\{(x,y)\in P_L\times P_R:f_L(x)=f_R(y)\}.
\]
Both projections are onto and the common map from $H$ to $Q$
has kernel $\ker f_L\times\ker f_R=K_LK_R$. Each partial kernel
element on either side can be paired with a lift of its value
on the other side. This recovers both diagrams. All constructions
take subgroups and images of finite powers of $Q$.
\end{proof}

\subsection{The class bound}
We give the short argument from \cite[\S6]{Li1} since it also
explains the minimum-length condition used below.

\begin{lemma}[Two chains]\label{lem:chain}
For descending chains of normal subgroups
$A_0\ge\cdots\ge A_{d+1}$ and $B_0\ge\cdots\ge B_{d+1}$
with $A_0=B_0=Q$ and $d\ge0$,
\[
 \bigcap_{a=0}^{d+1} A_aB_{d+1-a}
           =\prod_{a=0}^{d}(A_a\cap B_{d-a}).
\]
\end{lemma}
\begin{proof}
The intersection through index $j$ equals
$A_j\prod_{a<j}(A_a\cap B_{d-a})$, starting at $j=0$.
For $j\le d$ the product following $A_j$ lies in $B_{d-j}$. Intersecting with
$A_{j+1}B_{d-j}$ therefore retains that product and replaces
$A_j$ by $A_{j+1}(A_j\cap B_{d-j})$, by the modular law.
At $j=d+1$ the factor $A_{d+1}$ is absorbed by $A_d\cap B_0$.
\end{proof}

\begin{corollary}\label{cor:bound}
Extend $C_j=1$ for $j\ge n$. Then
\begin{equation}\label{eq:bound}
 [C_i,C_j]\le C_{i+j-1},\qquad
 \Cls(C_k)\le\left\lfloor\frac{n-2}{k-1}\right\rfloor\quad(k\ge2).
\end{equation}
\end{corollary}
\begin{proof}
Fix $U\subseteq L,V\subseteq R$ with $|U|+|V|\le i+j-1$.
Order both sets, writing $U_a,V_b$ for prefixes and
$U'_a,V'_b$ for suffixes, truncated at exhaustion.
Since $C_i\le A_{U_a}B_{V_{i-a}}$ for $0\le a\le i$,
Lemma~\ref{lem:chain} gives
\[
 C_i\le\prod_{a+b=i-1}(A_{U_a}\cap B_{V_b}),\qquad
 C_j\le\prod_{s+t=j-1}(A_{U'_s}\cap B_{V'_t}).
\]
For each pair of factors, $a+s\ge|U|$ or $b+t\ge|V|$.
Their commutator thus lies in $A_U$ or $B_V$. Pass to the
quotient by $A_U B_V$ and intersect over the tests. It follows
that $\gamma_h(C_k)\le C_{1+h(k-1)}$, giving the bound.
\end{proof}

\section{Prescribing every level}\label{sec:flag}
The test for Theorem~A uses all levels in a single construction.
For each $j=2,\ldots,n$ choose a finite generating list $\mathcal G_j$ of $D_j$,
which may be empty if $D_j=1$. For each $T=(U,V)\in\JJ_j$ and $g\in \mathcal G_j$
choose
\begin{equation}\label{eq:fact}
  g=x_{T,g}y_{T,g},\qquad x_{T,g}=1\ \text{if }U=L,\qquad
  y_{T,g}=1\ \text{if }V=R .
\end{equation}
Regard each occurrence of $x_{T,g}$ as a letter with support $U$,
and $y_{T,g}$ as one with support $V$. Include a fixed generating
list of $Q$ on each side with empty support.

\subsection{The least families forced by the letters}
For $S\subseteq L$ let $A_S^{(0)}$ be the normal closure in $Q$
of all left letters whose supports contain $S$. Simultaneously update
all entries by
\begin{equation}\label{eq:closure}
 A_S^{(m+1)}=A_S^{(m)}
 \prod_{\substack{P,T\subseteq L\\P\cup T\supseteq S}}
                  [A_P^{(m)},A_T^{(m)}].
\end{equation}
Do the same on $R$. Do not reset the full-block entries to $1$.
A nontrivial value there rules out the chosen assignment.
Denote the stationary families by $A^\circ,B^\circ$.

\begin{proof}[Proof of Theorem~A]
The entries remain normal, decrease under inclusion of supports
and increase in time. For a fixed $S$, the product in
\eqref{eq:closure} can be restricted to the nonempty bipartitions
of $S$. Indeed, if $P$ or $T$ contains $S$, normality puts the
commutator in $A_S^{(m)}$. Otherwise, put $U=P\cap S$. Both $U$
and $S\setminus U$ are nonempty, and $S\setminus U\subseteq T$.
Consequently
\[
 [A_P^{(m)},A_T^{(m)}]\le
 [A_U^{(m)},A_{S\setminus U}^{(m)}].
\]
The right side is itself one of the original factors.

The empty and singleton entries are stationary from the start.
By induction the entry at a nonempty $S$ is stationary by round
$|S|-1$, since its proper subsets have then supplied all their
commutators. As the products of commutators increase with $m$,
the stationary values can be computed directly by
\begin{equation}\label{eq:fast}
 A_S^\circ=A_S^{(0)}
    \prod_{\varnothing\ne U\subsetneq S}
             [A_U^\circ,A_{S\setminus U}^\circ].
\end{equation}
The same formula gives $B^\circ$. Each unordered bipartition need
only be used once, since $[H,K]=[K,H]$ for subgroups.
Thus at most $\max(l,r)-1$
simultaneous rounds suffice. At stationarity the commutator
inclusions in \eqref{eq:law} hold. Induction on $m$ shows that
any two decreasing normal families satisfying those inclusions
and containing the letters at their supports contain these
stationary families term by term.

Suppose the flag is realized. For each $T=(U,V)\in\JJ_j$,
$D_j\le A_U B_V$ by Lemma~\ref{lem:point}. Choose the factors
of its generators in these two subgroups. Minimality gives
$A^\circ_U\le A_U$ and $B^\circ_V\le B_V$. Thus the intersection
of the stationary products at size $j$ is contained in $D_j$.
It also contains $D_j$, since each product contains the generators.

Conversely, suppose all the equalities of Theorem~A hold. The equality
at $j=n$ says $A_L^\circ B_R^\circ=1$, forcing both terminal
entries to be trivial. Proposition~\ref{prop:real} realizes the
diagrams. Equation~\eqref{eq:J} now gives exactly the requested
filtration.
\end{proof}

The two inclusions have different roles. The generator equations
ensure that every prescribed element survives. The intersection
test excludes extra elements forced by choices made at any level.
There is no need to list the normal subgroups of $Q$ or search
over ambient groups. The number of assignments can nevertheless
be exponential in the number of free factorizations.

\subsection{How many rounds are needed?}
The round bound for \eqref{eq:closure} is attained even when the
flag is realizable. Let $l=r=m\ge2$, $Q=S_3$, $D_2=A_3$ and
$D_j=1$ for $j\ge3$. Use a single $3$-cycle as generator of
$D_2$ and empty lists at higher levels. At every mixed pair
factor the cycle into the same two transpositions. Their normal
closures are $S_3$, so on each side all singleton entries start
at $S_3$ and larger entries start at $1$. After round $t$, for
$0\le t\le m-1$, the entries of size at least two are
\[
       A_S^{(t)} =
       \begin{cases}
        A_3 & 2\le |S|\le t+1,\\
        1 & |S|>t+1 .
       \end{cases}
\]
Indeed, $[S_3,S_3]=[A_3,S_3]=A_3$ and $[A_3,A_3]=1$.
In the bipartition update, extending a nontrivial support by one
singleton is the only way to reach a larger size. The terminal
entry first becomes nontrivial in round $m-1$.

In contrast, factoring the cycle as itself times $1$ gives
$A_3$ at each left singleton and trivial entries at every other
nonempty support on either side. This realizes the flag:
every size-two mixed product is $A_3$, and at every higher size
some test uses at least two left coordinates and has trivial product.
This example measures the stabilization time of the synchronous
update. A different algorithm might reject the first assignment earlier.

\subsection{A four-coordinate obstruction}
To see what is lost by retaining only \eqref{eq:bound}, take
$|R|=1$. Given a normal flag satisfying those commutator
inclusions, set $A_U=D_{|U|+1}$ and use the unique right diagram.
Then \eqref{eq:law} follows from $|U\cup U'|\le|U|+|U'|$,
and \eqref{eq:J} realizes the flag. This is the singleton
criterion of \cite[Corollary~7.4]{Li1}. The following obstruction
appears as soon as both blocks have size two.

\begin{example}\label{ex:quaternion}
Let $N=\{\pm1,\pm i,\pm j,\pm k\}$ be the quaternion group,
$Z=Z(N)$, and $Q=N\rtimes\langle t\rangle$, with $t$ of order three cyclically
permuting $i,j,k$. Then
\[
                     Q\ \ge\ N\ \ge\ Z\ \ge\ 1
\]
occurs on $1+3$ and cannot occur on $2+2$.
Indeed, $[N,N]=Z$ and $[N,Z]=1$, so the singleton criterion
applies. The normal subgroups of $Q$ form precisely the displayed
chain. Inside $N$, the three subgroups of order four are permuted
transitively. If a normal subgroup maps onto $\langle t\rangle$, its commutators
with $N$ fill $N/Z$ modulo $Z$, since an element inducing the
three-cycle has no nonzero fixed vector on $N/Z$. No proper subgroup
of $N$ surjects onto $N/Z$, so this normal subgroup is all of $Q$.

For $2+2$, each product of a left and a right singleton entry must
contain $N$. In the chain of normal subgroups this forces either
both left entries or both right entries to contain $N$.
The two entries on that side commute by \eqref{eq:law}, a
contradiction. In particular the commutator inclusions on the flag
do not record its dependence on the split.
\end{example}

\section{Universal splits and the case of half coverage}\label{sec:univ}

By Section~\ref{sec:blocks}, full survival is equivalent to finding
two diagrams with
\begin{equation}\label{eq:full}
          A_U B_V=Q\quad\text{whenever } |U|+|V|\le k.
\end{equation}
For Theorem~B, we first give diagrams that depend only on the lower
central series. For the converse we use one group in which some
long commutators are forced to be nontrivial.

\subsection{A criterion for all groups of bounded class}
\begin{proof}[Proof of Theorem~B]
Write
\[
 a=\ceil{l/c}-1=\left\lfloor\frac{l-1}{c}\right\rfloor,\qquad
 b=\ceil{r/c}-1=\left\lfloor\frac{r-1}{c}\right\rfloor .
\]
Suppose $a+b\ge k-1$. Use $A_\varnothing=Q$. For $U\ne\varnothing$
use $A_U=\gamma_{\lceil |U|/a\rceil}(Q)$ if $a>0$, and $A_U=1$
if $a=0$. Define the right entries with $b$ in the same way.
The terminal entries vanish since $ca<l$ and $cb<r$. The inclusions
$[\gamma_s,\gamma_t]\le\gamma_{s+t}$ and subadditivity of the ceiling
give the commutator rule. For each test in \eqref{eq:full} either
$|U|\le a$ or $|V|\le b$. The corresponding entry is $Q$.

For the converse fix a prime $p$. Take a three-dimensional
$\F_p$-space $W$ with basis $e_1,e_2,e_3$. Use the truncated
tensor algebra $J=\bigoplus_{s=1}^c W^{\otimes s}$ with concatenation,
setting all terms of higher degree to zero. After adjoining an
identity, take
\[
               Q=\langle 1+e_1,1+e_2,1+e_3\rangle\le 1+J.
\]
This is a finite $p$-group. The degree-one map $\tau:Q\to (W,+)$
is onto. For $x\in J^s$, $y\in J^t$ one has
\[
        [1+x,1+y]\equiv 1+xy-yx\pmod {J^{s+t+1}},
\]
as follows by subtracting the two products before multiplying by
$((1+y)(1+x))^{-1}$. Thus $\Cls(Q)\le c$.

For $c\ge2$, a left-normed commutator of $c$ elements is nontrivial
whenever their first two degree-one images are independent and the
others are nonzero. Indeed, its degree-$c$ part is the iterated
tensor bracket on these images. The first bracket is nonzero.
In the untruncated tensor algebra a homogeneous element of degree
$j$ commuting with a nonzero letter $w$ is a multiple of
$w^{\otimes j}$. In a basis beginning with $w$, the identity
$uw=wu$ forces every word of $u$ to start with $w$.
Cancel this letter and induct on $j$. A nonzero bracket of length
at least two maps to zero in the symmetric algebra, whereas
$w^{\otimes j}$ has nonzero image. Consequently the next bracket
cannot vanish. All the degrees used are at most $c$.
This argument also gives $\Cls(Q)=c$, immediate for $c=1$.

Partition $L$ into $c$ sets, allowing empty parts, of size at most
$\lceil l/c\rceil$. The commutator of the $c$ corresponding
subgroups is trivial by \eqref{eq:law}. For $c\ge2$ some part
$U$ must satisfy $\dim\tau(A_U)\le1$. Otherwise choose independent
vectors from the first two images and nonzero vectors from the
remaining ones, contradicting the previous paragraph.
For $c=1$ take $U=L$. Applying the argument on the right gives a
part $V$ with $\dim\tau(B_V)\le1$. Their images cannot span $W$.
If \eqref{eq:ceil} fails, $|U|+|V|\le k$, contradicting
\eqref{eq:full}. The same $Q$ works for all splits and orders.
\end{proof}

At the minimum length $n=c(k-1)+2$ allowed by \eqref{eq:bound}
for a group of class $c$, universality holds precisely when
$l\equiv r\equiv1\pmod c$. Indeed, the two remainders on dividing
$l-1$ and $r-1$ by $c$ must both vanish for $a+b\ge k-1$.

\subsection{An individual group at half coverage}
Let $n=2k$ with $k\ge2$. By \eqref{eq:bound}, full survival forces
$\gamma_3(Q)=1$. For such a group write $W=Q/Z(Q)$ and
$Q'=[Q,Q]$ additively.
The alternating biadditive map
\[
       \beta:W\times W\longrightarrow Q',\qquad
       \beta(xZ(Q),yZ(Q))=[x,y]
\]
has zero radical. An endomorphism $P$ of the abelian group $W$
has an adjoint $P^*$ if $\beta(Pu,v)=\beta(u,P^*v)$ for all $u,v$.
The adjoint is unique when it exists. We impose no field structure
on $W$.

\begin{theorem}\label{th:half}
At $l+r=2k$, full survival is equivalent to $\gamma_3(Q)=1$
together with the following parity condition.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $l,r$ are odd there is no additional restriction.
\item If $l,r$ are even, there must be an idempotent
$P\in\operatorname{End}(W)$ having an adjoint such that $P-P^*$
is an automorphism.
\end{enumerate}
\end{theorem}
\begin{proof}
For odd sizes use Theorem~B with $c=2$. Suppose both sizes
are even and full survival holds. Divide
each block into two complementary halves. In $W$ let $X_1,X_2$
be the images of the entries for the left halves, and $Y_1,Y_2$
those for the right halves. By \eqref{eq:law} and \eqref{eq:full},
\begin{equation}\label{eq:four}
 X_1\perp X_2,\qquad Y_1\perp Y_2,\qquad
                 X_i+Y_j=W\quad(1\le i,j\le2).
\end{equation}
Each $X_i\cap Y_j$ is orthogonal to $X_{3-i}+Y_{3-j}=W$, hence is
zero. Project onto $X_1$ along $Y_1$ by $P$ and onto $Y_2$ along
$X_2$ by $P^*$. For $u=x_1+y_1$ and $v=x_2+y_2$, both sides of
the adjoint identity equal $\beta(x_1,y_2)$. If $Pu=P^*u$, this
common value belongs to $X_1\cap Y_2=0$. Then $u\in Y_1\cap X_2=0$.
Finiteness gives the required automorphism.

Conversely, $(P^*)^2=P^*$ by adjointness and zero radical. Set
\[
 X_1=\im P,\qquad Y_1=\ker P,\qquad X_2=\ker P^*,\qquad Y_2=\im P^* .
\]
Adjointness gives both orthogonalities. The idempotents give the
sums $X_i+Y_i=W$. The image of $P-P^*$ lies in $X_1+Y_2$ and,
on writing $P-P^*=(1-P^*)-(1-P)$, also in $X_2+Y_1$.
This proves \eqref{eq:four}.

To recover diagrams, mark one coordinate on each side. Write
$\pi:Q\to W$ for the projection. On the left use
\[
 A_U=
 \begin{cases}
 Q & |U|<l/2,\\
 \pi^{-1}(X_1) & |U|=l/2\text{ and }U\text{ contains the mark},\\
 \pi^{-1}(X_2) & |U|=l/2\text{ and }U\text{ omits the mark},\\
 Q' & l/2<|U|<l,\\
 1 & U=L .
 \end{cases}
\]
Use $Y_1,Y_2$ on the right. All proper-set entries contain $Q'$
and are therefore normal. The families decrease since $Q'\le Z(Q)$.
For a full union either one entry is central or the sets are
complementary halves, whose entries commute. Thus
\eqref{eq:law} holds. For \eqref{eq:full} either one set is smaller
than half its block or both are halves. In the latter case use the
cross sums of \eqref{eq:four} and the full preimages under $\pi$.
\end{proof}

\begin{example}[Two groups at the same class]\label{ex:exterior}
The upper unitriangular group of degree three over $\F_p$ has
$W=\F_p^2$ with its determinant pairing. The two coordinate
projections are mutually adjoint and their difference is invertible,
even for $p=2$.

For the opposite outcome take $W=\F_p^3$ with basis $e_i$ and set
$E_p=W\times\bigwedge^2 W$ with product
\[
 (u,z)(v,t)=\left(u+v,z+t+\sum_{i<j}u_i v_j\,e_i\wedge e_j\right).
\]
The bilinear correction gives associativity, and its alternating
part is $u\wedge v$. The center and derived subgroup both equal the
second factor. A subspace of dimension at least two has zero
orthogonal complement. If any of the four subspaces in
\eqref{eq:four} has dimension at least two, its partner on that
side is zero. Both opposite subspaces must then be $W$, contrary
to orthogonality. Four subspaces of dimension at most one cannot
give the cross sums either. Thus $E_p$ works exactly for odd block
sizes at half coverage.
\end{example}

\section{Nilpotent quotients and successive lifting}\label{sec:lift}
Here only $C_k=Q$ is prescribed. For a nilpotent target we can
replace the subgroup computation by a finite system of group
equations. The corresponding graded brackets are multilinear in
their separate leaves. Several leaves may contain unknowns, even
the same unknown, so the initial graded equations can be nonlinear.

\subsection{Covering words}
Choose generators $g_1,\ldots,g_d$ of $Q$. For each
$T=(U,V)\in\JJ_k$ factor each $g_h$ as in \eqref{eq:fact},
writing $x_{T,h},y_{T,h}$ for the factors.
There are two lists of letters. The left list contains $x_{T,h}$
with support $U$, and the right list contains $y_{T,h}$ with support
$V$. Each list also includes the $g_h$ with empty support. Discard letters
forced to be the identity by a full support. Keep the other
letters, even if their value happens to be $1$. A bracket word is a
letter or a binary commutator of two bracket words in the same
list, allowing repetitions and all orders. Its support is the union of
the supports of its leaves. A covering word has support the whole
block of its list. Its length is its number of leaves.

\begin{theorem}[Generator test for a prescribed quotient]\label{th:splitword}
Let $Q$ have nilpotency class at most $c$, where $c\ge1$.
A split realization with $C_k=Q$ exists if and only if
\eqref{eq:fact} can be chosen so that
\begin{equation}\label{eq:splitwords}
       w=1\qquad\text{for every covering word of length at most }c .
\end{equation}
The test works for any finite generating list. Both block images can
be taken to be determined by their projections on at most two coordinates.
\end{theorem}
\begin{proof}
In a realization $A_U B_V=Q$ for every $T\in\mathcal J_k$.
Choose factors from $A_U$ and $B_V$. The support-union law \eqref{eq:law}
puts each bracket word in the subgroup indexed by its support.
The terminal subgroups are trivial.

Conversely, for $S\subseteq L$ let $A_S^0$ be the subgroup generated
by all left word values whose supports contain $S$, without a length
bound. Longer words than $c$ vanish because brackets of weights
$i,j$ lie in $\gamma_{i+j}(Q)$. The subgroup is normal. Indeed
commuting a generating word with any $g_h$ produces another allowed
word, so conjugation by $g_h$ sends the subgroup into itself and
finiteness gives equality. The empty index gives $Q$ and the full
index gives $1$. The family decreases, and
\[
                 [A_S^0,A_{S'}^0]\le A_{S\cup S'}^0.
\]
For this inclusion pass to the quotient by the right side, where
each pair of generators commutes. The right list gives $B_V^0$ with
the same properties. These are the least possible families satisfying
\eqref{eq:law} and containing the designated letters at their supports.

For $(U,V)\in\mathcal J_k$ the normal product $A_U^0B_V^0$ contains
all $g_h$. Every smaller mixed test extends to one in $\mathcal J_k$,
and tests meeting just one block have a factor $Q$. Thus all required
products equal $Q$. Apply Proposition~\ref{prop:real}.
\end{proof}

For a nilpotent group, the same word construction computes the
least families in Section~\ref{sec:flag} if letters from all levels
are included. One still needs the intersection tests at each level.

\subsection{One finite source group}
Fix also a positive exponent bound $e$ in the sense that
$\exp(Q)$ divides $e$. Use formal generators $g_h$ and one free
$x_{T,h}$ per unconstrained factorization. Substitute
$y_{T,h}=x_{T,h}^{-1}g_h$ and the forced values in the two lists.
Start with the free nilpotent group of class at most $c$ on these
symbols, divide by the verbal subgroup of $e$th powers,
and impose \eqref{eq:splitwords}. Call the result $U_{L,R,k,d,c,e}$.
It is finite, since its lower central quotients are abelian of exponent
dividing $e$ and are generated by the images of finitely many
commutators in the generator symbols. Given any $d$ generators of
$Q$ in this class and exponent range, the prescribed split exists
exactly when their assignment to the distinguished symbols extends to
a homomorphism $U_{L,R,k,d,c,e}\to Q$. Such a map is automatically
onto. This reformulation also shows that realizability with $C_k=Q$
passes to quotients.

\subsection{A sequence of linear lifting obstructions}
Let $\Gamma_i=\gamma_i(Q)$ and $M_i=\Gamma_i/\Gamma_{i+1}$, writing
$M_i=0$ for $i>c$. Use the graded Lie ring $\bigoplus_i M_i$ with
bracket induced by the group commutator. We need only the facts that
$[\Gamma_i,\Gamma_j]\le\Gamma_{i+j}$ and that taking commutators
induces biadditive maps $M_i\times M_j\to M_{i+j}$, as follows from
the two product commutator identities. Let $\mathcal X$ index the
free $x_{T,h}$ and let $\mathcal W_t$ be the list of covering
bracket words of length $t$. The forced identities have been removed,
so every such word has length at least two.

First choose $\xi\in M_1^{\mathcal X}$. Evaluate the letters in $M_1$,
giving the free left letters the values $\xi_{T,h}$ and the corresponding
right letters $\bar g_h-\xi_{T,h}$. A forced factorization uses the
fixed value $\bar g_h$ on its surviving side. Require each word in
$\mathcal W_t$ to vanish in $M_t$ using the graded brackets, for
$2\le t\le c$. This is the
\emph{graded test}. Fixed generators on empty supports also enter
these words. For a passing choice define, for
$1\le i\le c-2$, a homomorphism
\begin{equation}\label{eq:splitD}
 \partial_i(\xi):M_{i+1}^{\mathcal X}\ \longrightarrow\
         \bigoplus_{t=2}^{c-i} M_{t+i}^{\mathcal W_t}.
\end{equation}
In a component indexed by $w$, sum over the leaves of $w$, replacing
one leaf at a time by its increment and retaining the initial
degree-one values at the others. The increment of a free left letter
is its argument in $M_{i+1}$, that of the corresponding right letter
is its negative, and all fixed increments are zero. Multilinearity
makes this a homomorphism.

\begin{theorem}[Exact lifting test]\label{th:splitlift}
Start with a solution $\xi$ of the graded test. At step
$1\le i\le c-2$, suppose the current factors lift $\xi$ and
each covering word $w$ of length $t$ has value in $\Gamma_{t+i}$.
For $i=1$ this holds for arbitrary lifts of $\xi$.
Let $b_i$ record the classes of the word values in $M_{t+i}$
in the target of \eqref{eq:splitD}. The choice modulo
$\Gamma_{i+1}$ extends to one with $w\in\Gamma_{t+i+1}$ for all
$t,w$ if and only if
\[
            [b_i]=0\quad\text{in }\operatorname{coker}\partial_i(\xi).
\]
When this holds, the possible increments of the free factors modulo
$\Gamma_{i+2}$ form a coset of $\ker \partial_i(\xi)$. Full survival holds if and only if
some initial choice admits a sequence of these lifts through $i=c-2$.
There are no further tests after the initial one for $c\le2$.
For $c=3$ each passing initial choice requires just one linear
consistency test.
\end{theorem}
\begin{proof}
Replace a free left value $x$ by $xu$ with $u\in\Gamma_{i+1}$.
The paired right value $y$ becomes $u^{-1}y$, with the claimed
increment because $\Gamma_{i+1}/\Gamma_{i+2}$ is central modulo
$\Gamma_{i+2}$. For a word of length $t$, its change lies in
$\Gamma_{t+i}$ and its class there modulo $\Gamma_{t+i+1}$ is the
sum of the single-leaf changes above. Indeed, consider a node
whose children have lengths $a,b$, with values $A\in\Gamma_a$
and $B\in\Gamma_b$. Write the new values as $Au,Bv$ with
$u\in\Gamma_{a+i}$ and $v\in\Gamma_{b+i}$. Then
\begin{equation}\label{eq:variation}
 [Au,Bv]\equiv [A,B]\,[u,B]\,[A,v]\pmod{\Gamma_{a+b+i+1}}.
\end{equation}
To verify this, write $x^y=y^{-1}xy$ and expand using
$[xy,z]=[x,z]^y[y,z]$ and $[x,yz]=[x,z][x,y]^z$.
The two corrections are central modulo $\Gamma_{a+b+i+1}$,
and $[u,v]\in\Gamma_{a+b+2i}$ vanishes there.
Conjugating $[A,B]$ by $u$ or $v$ also leaves its class unchanged
since $u,v\in\Gamma_{i+1}$. Induction on the bracket tree gives
the formula, counting each occurrence of a repeated variable.

Consequently $b_i$ changes by precisely $\partial_i(\xi)$ of the tuple
of increments. Its cokernel class is independent of the chosen
representatives, and the solution set of $\partial_i(\xi)u=-b_i$ gives
exactly the asserted extensions. Initial word values reduce to the
graded brackets in $M_t$. At the end all covering words of length
$t\ge2$ lie in $\Gamma_{t+c-1}=1$ for $c\ge2$. No choices of
lifts through the final central subgroup $\Gamma_c$ can affect
these words. In class one every such word is trivial. Theorem~\ref{th:splitword} completes the proof.
\end{proof}

All linear tests here are over finite abelian groups, including for
groups whose class is at least their smallest prime divisor. The
matrices depend on the initial choice alone. Their right sides can
depend on all prior choices, so discarding alternative lifts without
further justification could lose a solution. There is no claim of a
polynomial bound on this search.

For example, when $c=3$ only length-two words can contribute a
new equation after the graded test. For such a word $[a,b]$, let
$u_a,u_b\in M_2$ be the increments prescribed by its leaves.
In $M_3$ the equation reads
\[
       [u_a,\bar b]+[\bar a,u_b]=-[a,b]_{\Gamma_3}.
\]
On the right we evaluate the group commutator on the current
lifts and take its class in $M_3$. The two brackets on the left
are graded. The example below makes both terms on the left vanish
for a word with nonzero right side.

\section{A discrepancy visible only at the last lift}\label{sec:last}
Here $l=2$, $r=c$, $k=2$ and $c\ge3$. We prove Theorem~C by
adding a central correction to the group law with values in the
last nontrivial term of the lower central series. We construct an assignment reaching the last step, then
prove that its graded values are forced and no changes of lifts
can remove the obstruction.

\subsection{A central correction}
Let $X$ have dimension two over $\mathbb F_p$. Take a space $Y$ of
dimension $m=2$ if $p\ge c$, and $m=c$ otherwise. Fix a basis
$u_1,\dots,u_m$ of $Y$. Form the commutative graded algebra
\[
 S=\mathbb F_p[u_1,\ldots,u_m]/
       (u_1^p,\ldots,u_m^p,\ \text{all monomials of degree }c).
\]
Thus $S_1=Y$. Products of $c-1$ nonzero linear forms survive
if $p\ge c$, since the defining ideal has no terms of degree
$c-1$ in that case. For $p<c$, any $c-1$ independent linear
forms can be sent to $u_1,\ldots,u_{c-1}$ by an invertible linear
change. This preserves the ideal by the characteristic-$p$ power
law, and the squarefree monomial $u_1\cdots u_{c-1}$ survives. In particular
$S_{c-1}\ne0$. For $y=\sum_i a_i u_i$ put
\[
              h_y=\prod_{i=1}^m(1+u_i)^{a_i}\in S^\times .
\]
The exponents are well defined modulo $p$ since $(1+u_i)^p=1$.
Then $h_{y+y'}=h_yh_{y'}$, and $h_y$ starts with $1+y$.

Write $E_j=X\otimes S_j$ for $0\le j<c$, identify $E_0=X$,
and set $T=E_{c-1}$ and $D=\bigwedge^2Y$. Choose an alternating
bilinear map $\delta:X\times X\to T$ and bilinear maps $f,g$ with
\[
 f(x,x')-f(x',x)=\delta(x,x'),\qquad
 g(y,y')-g(y',y)=y\wedge y' .
\]
These exist in every characteristic by assigning the required
values above the diagonal of an ordered basis and zero elsewhere.
Use $f=0$ when $\delta=0$. On $M=X\otimes S$ and
$P=Y\oplus D$ define products
\[
 v*v'=v+v'+f(v_0,v'_0),\qquad
 (y,d)*(y',d')=(y+y',d+d'+g(y,y')),
\]
where $v_0$ is the degree-zero part of $v$. These are group laws
by bilinearity and centrality of the corrections. Let $(y,d)$ act
on $M$ by multiplication by $h_y$ in the second tensor factor.
This preserves the first product since the action fixes $T$ and
leaves the degree-zero component unchanged. Define
$Q_\delta=M\rtimes P$.

Put $E_{\ge j}=\bigoplus_{a\ge j}E_a$, with the empty sum zero.

\begin{lemma}\label{lem:twisted}
Write $(v,y,d)$ for an element of $Q_\delta$, and $x=v_0$ for
its $X$-component. The commutator of $(v,y,d)$ and $(w,z,e)$,
in this order, equals
\begin{equation}\label{eq:twisted}
 \bigl(h_{-y-z}((1-h_z)v+(h_y-1)w)+\delta(x,w_0),\,0,\,y\wedge z\bigr).
\end{equation}
The group has class $c$, with
\[
 \Gamma_2=E_{\ge1}\times D,\qquad
 \Gamma_t=E_{\ge t-1}\quad(3\le t\le c+1).
\]
The graded Lie ring and the quotient by $\Gamma_c$ are independent
of $\delta$ up to the identifications of the underlying coordinates.
\end{lemma}
\begin{proof}
For elements $a,b$ in the stated order the $M$-coordinate of $ab$
is $v+h_y w+f(x,w_0)$. The $P$-coordinate is
$(y+z,d+e+g(y,z))$. To solve $ba[a,b]=ab$, the correcting
element has degree-zero and $Y$ components zero, so there is no
further bilinear correction. Its $M$-coordinate is acted on by
$h_{y+z}$, which fixes $T$. This proves \eqref{eq:twisted}.

The displayed $\Gamma_2$ contains all commutators. To see equality,
put $a_i=(0,u_i,0)$. For $v\in M$, the element
$[a_i^{-1},v^{-1}]$ equals $(h_{u_i}v)*v^{-1}=u_iv$.
These products span $E_{\ge1}$, and commutators of pure $Y$ elements
span $D$. The subgroup $D$ is central. On each positive-degree
tail the same products span the next tail, and the formula puts
all commutators of that tail with $Q_\delta$ in the next one.
Since $T\ne0$, the class is exactly $c$.

The first layer is $X\oplus Y$. The bracket on it is
\begin{equation}\label{eq:graded}
 [(x,y),(x',y')]=(x'\otimes y-x\otimes y',\,y\wedge y')
                              \in E_1\oplus D .
\end{equation}
In higher layers bracketing on the left by a degree-one element
multiplies a positive-degree tensor by its $Y$-component. All
brackets with $D$ and all brackets between positive-degree
tensors are zero. These formulas are independent of $\delta$.
The correction in the group law lies in $T=\Gamma_c$, so it also
disappears in the quotient by $\Gamma_c$.
\end{proof}

Choose $\delta\ne0$, possible since $\dim X=2$ and $T\ne0$,
and put $Q_1=Q_\delta$. Let $Q_0$ have zero correction.
For instance, at $c=3$ and odd $p$ both groups have order $p^{15}$.

\subsection{An assignment reaching the final lift}
Take any finite generating list of $Q_\delta$. At every mixed
pair use the semidirect product factorization
\[
       g_h=(v_h,y_h,d_h)=(v_h,0,0)\,(0,y_h,d_h).
\]
Thus the left letters with nonempty support belong to $M$ and
the corresponding right letters belong to $P$. Empty-support
generators are still allowed on both sides.

A right covering word has length at least $c$. At length exactly
$c$ all leaves have nonempty support, so the word vanishes since
$P$ has class at most two. Longer words vanish by the class bound.
On the left, select two leaves with different nonempty supports.
At their lowest common ancestor, both children take values in $M$
by normality. If either child is a bracket, its value lies in
$[M,Q_\delta]\le E_{\ge1}$, which centralizes $M$. If both are
leaves, their bracket belongs to $T$ and is killed by any further
bracket. Thus all left covering words of length at least three vanish.

The remaining left covering words have length two and values
$\delta((v_h)_0,(v_{h'})_0)\in\Gamma_c$. Thus $Q_0$ passes the word test of
Theorem~\ref{th:splitword}. For $Q_1$ the same choice passes
the graded test, and the length-two values lie in
$\Gamma_{2+i+1}$ for $1\le i<c-2$. This supplies the promised
branch, including the case $c=3$ when there are no earlier lifts.

\subsection{Uniqueness in degree one and failure at the last lift}
Consider \emph{any} solution of the graded test. In $X\oplus Y$
let $U_1,U_2$ be the spans of the left letters at the respective
singleton supports. Let $V_1,\ldots,V_c$ be the right analogues.
At a fixed pair of supports the sums of paired letters are the
generator images, which span $X\oplus Y$. The graded covering
brackets vanish on the letters and are multilinear. Thus
\begin{equation}\label{eq:span}
 U_i+V_j=X\oplus Y\quad\text{for all }i,j,\qquad
 [U_1,U_2]=0,\qquad [V_{\sigma(1)},\ldots,V_{\sigma(c)}]=0
\end{equation}
for every permutation $\sigma$ of the right supports.
If some $U_i$ has dimension at most one, every $V_j$ has
codimension at most one. Choose $0\ne x\in V_1\cap X$ and
$0\ne y_j\in V_j\cap Y$ for $2\le j\le c$. When $p<c$ choose
the $y_j$ successively independent, which is possible since each
intersection has dimension at least $c-1$. In either range of $p$,
\[
       [x,y_2,\ldots,y_c]=(-1)^{c-1}x\otimes y_2\cdots y_c\ne0,
\]
a contradiction. Thus both $U_i$ have dimension at least two.
For $y\ne0$ the centralizer of $(x,y)$ in degree one is exactly
its span. Indeed \eqref{eq:graded} first gives $y'=\lambda y$
and then $x'=\lambda x$. Neither $U_i$ can contain such a vector
since the other subspace centralizes it. Hence $U_1=U_2=X$.

Each $V_j$ now projects onto $Y$. For $v=(x,y)$ and $w=(x',z)$
from distinct right supports, the $E_1$ component
$x'\otimes y-x\otimes z$ of $[v,w]$ must vanish.
Otherwise some linear functional on $X$ sends this tensor to a
nonzero linear form $b$ in $Y$. Choose the $Y$-components at the other
$c-2$ supports so that $b y_3\cdots y_c\ne0$
(extend $b$ to an independent list when $p<c$).
The next bracket kills the central $D$ component. Applying the
functional on the $X$ factor of the resulting $c$-fold bracket gives
$(-1)^{c-2}b y_3\cdots y_c$, contrary to \eqref{eq:span}.
For each $v$ choose $z$ outside the span of $y$. The tensor equality
forces $x=0$. Thus every $V_j=Y$, and the two graded factors of
each generator are its projections onto $X$ and $Y$. This proves
uniqueness in degree one.

Since $\delta\ne0$, some two left letters on opposite supports
have degree-one values $x,x'$ with $\delta(x,x')\ne0$.
All their lifts lie in $M\times D$. By \eqref{eq:twisted}
their commutator equals $\delta(x,x')$ for every choice of
representatives. At $i=c-2$ this is a nonzero component of
$b_i$ in $M_c$. The corresponding component of $\partial_i(\xi)$ is
zero, since $M\times D$ centralizes $\Gamma_2$ and
$\Gamma_{c-1}\le\Gamma_2$. The last lift is therefore impossible
on every branch. This proves Theorem~C.

\section{Rigidity at the shortest total length}\label{sec:rigid}

At the minimum length the top commutator imposes a direct sum
decomposition. Let $Z_j(Q)$ be the upper central series, with $Z_0(Q)=1$.

\begin{lemma}[Separation modulo the upper central series]
\label{lem:splitseparate}
Assume $C_k=Q$. For arbitrary $U\subseteq L$, $V\subseteq R$
and $j\ge0$,
\[
 |U|+|V|+j(k-1)\ge n-1
 \quad\Longrightarrow\quad
 (A_U Z_j(Q))\cap(B_V Z_j(Q))=Z_j(Q).
\]
\end{lemma}
\begin{proof}
Induct on $j$. For $j=0$ one of $U,V$ is a whole block.
For $j>0$ take $x$ in the intersection. Order $L\setminus U$
and $R\setminus V$, writing $P_a,T_b$ for their respective
prefixes, truncated at exhaustion. Full survival and
Lemma~\ref{lem:chain} give
\[
                Q=\prod_{a+b=k-1}(A_{P_a}\cap B_{T_b}).
\]
For any $y$ in the indicated factor the commutator $[x,y]$ lies in
\[
    (A_{U\cup P_a}Z_{j-1}(Q))\cap(B_{V\cup T_b}Z_{j-1}(Q)).
\]
Indeed the contributions from $Z_j$ lie in $Z_{j-1}$, and the
other contributions are controlled by \eqref{eq:law}. If either
block is exhausted, this intersection is contained in $Z_{j-1}$.
Otherwise exactly $k-1$ new coordinates were used, and induction
gives the same conclusion. Hence $[x,Q]\le Z_{j-1}(Q)$.
\end{proof}

\begin{theorem}[A necessary weight decomposition at minimum length]
\label{th:splitrigid}
Suppose $Q$ has class $c\ge2$, $n=c(k-1)+2$ and $C_k=Q$.
Use bars for images in the abelian group $W=Q/Z_{c-1}(Q)$.
For every $|U|+|V|=k$ one has
\[
                        W=\bar A_U\oplus\bar B_V .
\]
Choose any orders on the blocks, with prefixes $L_a,R_b$
truncated at exhaustion. Then
\begin{equation}\label{eq:splitweight}
 W=\bigoplus_{a=0}^{k-1} W_a,\qquad
 W_a=\bar A_{L_a}\cap\bar B_{R_{k-1-a}} .
\end{equation}
The isomorphism types of the summands are independent of the
orders, for the given realization. If the Sylow $p$-subgroup of $Q$
has class $c$, let $S_p=\{a:p\mid |W_a|\}$. Necessarily
\[
                 |L|-1\in \underbrace{S_p+\cdots+S_p}_{c\ \text{summands}} .
\]
\end{theorem}
\begin{proof}
The group $W$ is abelian since $\gamma_2(Q)\le Z_{c-1}(Q)$.
The first direct sums follow from Lemma~\ref{lem:splitseparate}
with $j=c-1$ and \eqref{eq:full}. They also hold for truncated
prefixes of nominal lengths adding to $k$, since a truncated side
has trivial image and the product still fills $Q$.
Decomposing along $\bar A_{L_{a+1}}\oplus\bar B_{R_{k-1-a}}$
gives $\bar A_{L_a}=\bar A_{L_{a+1}}\oplus W_a$. The last
group $\bar A_{L_k}$ vanishes by the complementary empty prefix
on the right. This proves \eqref{eq:splitweight}.
The same decomposition with the sides exchanged gives
\[
 W_a\cong\bar A_{L_a}/\bar A_{L_{a+1}}
     \cong\bar B_{R_{k-1-a}}/\bar B_{R_{k-a}} .
\]
When the left order changes, the right quotient stays fixed,
and conversely. This proves the asserted invariance.

Finally, a nonzero left-normed $c$-fold commutator on the Sylow
$p$-subgroup gives a nonzero multilinear bracket on the $p$-part
of $W$. To justify the factorization, first use
$\gamma_{c+1}(Q)=1$ to view this commutator as a graded bracket
on $Q/\gamma_2(Q)$ with values in $\gamma_c(Q)$.
The inclusion
$[Z_i(Q),\gamma_h(Q)]\le Z_{\max(0,i-h)}(Q)$ follows by induction
on $h$. For $i\ge1$, $h>1$ work modulo $Z_{\max(0,i-h)}$.
The subgroups $[[Z_i,\gamma_{h-1}],Q]$ and
$[[Z_i,Q],\gamma_{h-1}]$ vanish there by induction, so
$[[\gamma_{h-1},Q],Z_i]$ does as well by the three-subgroup lemma.
An input in $Z_{c-1}$ in slot $s\ge2$ therefore puts the partial
bracket in $Z_{c-s}$, killed by the remaining $c-s$ brackets.
For the first slot this is the definition of $Z_{c-1}$.

Expand one slot at a time by \eqref{eq:splitweight}, putting
unused coordinates first on each side. Retain a nonzero term and
mark the two prefixes for that summand. Its weight lies in $S_p$.
If the marks ever cover one block, lift the chosen entries to
their indicated subgroups on that side and the remaining entries
arbitrarily. By \eqref{eq:law} the bracket then vanishes.
Hence each step uses $k-1$ new positions. The $c$ steps use
$n-2$ in total, leaving one on each side. The left weights
therefore sum to $l-1$.
\end{proof}

If $|S_p|=1$, even if $S_p=\{0\}$, then $c$ divides both $l-1$
and $r-1$. Thus failure of the congruence in Theorem~B forces at
least two weights for every prime attaining class $c$.

\begin{example}[The summands can move]\label{ex:orders}
Take $Q$ dihedral of order eight, $l=2$, $r=4$, $k=3$.
Let $X,Y,Z$ be the lines of $W=Q/Z(Q)\cong\F_2^2$. Use the
preimage of $X$ at both left singletons. On the right put $Q$
at singletons and $Z(Q)$ at triples. Give complementary pairs
of two-element sets the same preimage of $Y$ or $Z$, using
both lines. These preimages are abelian, and $X+Y=X+Z=W$,
so \eqref{eq:law} and \eqref{eq:full} hold with the usual end
entries. The first two right coordinates determine whether
$W_0=Y$ or $W_0=Z$.
\end{example}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.



\begin{thebibliography}{99}
\small\raggedright
\bibitem{BSZ}
K.~Bauer, D.~Sen and P.~Zvengrowski,
A generalized Goursat lemma, \arxiv{1109.0024v3} (2015).
\bibitem{Fer}
A.~Ferudun, \href{https://eulersolve.org/papers/kou-13-19/}{Quotients of subdirect products and regular $p$-groups
(Kourovka Notebook Problem 13.19)}, preprint (2026).
\bibitem{GT}
B.~Green and T.~Tao, The quantitative behaviour of polynomial orbits
on nilmanifolds, \emph{Ann. of Math.} (2) \textbf{175} (2012),
465--540. \doi{10.4007/annals.2012.175.2.2}.
\bibitem{KMR}
K.~A.~Kearnes, P.~Mayr and N.~Ru\v{s}kuc,
Solvable quotients of subdirect products of perfect groups are nilpotent,
\emph{Bull. Lond. Math. Soc.} \textbf{50} (2018), 1016--1026.
\doi{10.1112/blms.12196}. See also \arxiv{1804.02999}.
\bibitem{Li1}
Y.~Li, Foundations of projection compatibility,
preprint (2026). \hexagon{2612.09265v1}.
\bibitem{Li2}
Y.~Li, Complete realization and minimal size of higher compatibility
obstructions, preprint (2026). \hexagon{2612.09272v1}.
\bibitem{MS}
D.~Matei and A.~I.~Suciu, Counting homomorphisms onto finite
solvable groups, \arxiv{math/0405122v3} (2005).
\bibitem{Wilson}
J.~B.~Wilson, Finding central decompositions of $p$-groups,
\arxiv{0801.3434v2} (2008).
\bibitem{Filters}
J.~B.~Wilson, More characteristic subgroups, Lie rings, and
isomorphism tests for $p$-groups, \emph{J. Group Theory}
\textbf{16} (2013), 875--897. \doi{10.1515/jgt-2013-0026}.
\end{thebibliography}
\end{document}